\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{enumitem}
\usepackage{booktabs}
\definecolor{ink}{HTML}{184D63}
\definecolor{dualc}{HTML}{B4472E}
\definecolor{cellc}{HTML}{CFE0E8}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Connection probabilities of critical random-cluster models in polygons},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, Potts model, percolation, crossing probabilities, multiple SLE, conformal loop ensemble}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Hh}{\mathbb H}
\newcommand{\1}{\mathbf 1}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\sph}{\widehat{\mathbb C}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\LP}{\mathrm{LP}}
\newcommand{\CLE}{\mathrm{CLE}}
\newcommand{\SLE}{\mathrm{SLE}}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cF}{\mathcal F}
\newcommand{\cT}{\mathcal T}
\newcommand{\cU}{\mathcal U}
\newcommand{\sep}{\beta_0}
\newcommand{\tot}{\beta_1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\setlist{itemsep=1.5pt,topsep=3pt,parsep=1pt}
\tikzset{every picture/.append style={line width=0.6pt}}
\title{\bfseries Connection probabilities of critical\\ random-cluster models in polygons}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 23, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25576706}}
\begin{document}
\maketitle
\begin{abstract}
Take a critical random-cluster model on the square lattice with cluster weight \(1\le q<4\) in a Jordan domain, and wire \(N\) disjoint arcs of the boundary. The wired arcs can be joined to each other outside the domain in any way, also with crossings. We show that for every \(N\) the probability that the open clusters inside connect the arcs in a given pattern converges, and that the limit is the one predicted by conformal field theory: an explicit power of \(q\) times a pure partition function of multiple \(\SLE_\kappa\), normalized, with \(\kappa=4\pi/\arccos(-\sqrt q/2)\). For planar wirings this is a conjecture of Feng, Peltola and Wu, here in Jordan domains. For \(q=1\) it gives the crossing probabilities of critical bond percolation between any number of arcs. For \(q=3\) it gives the law of the boundary spins of the three-state Potts model when each arc is forced to have a single colour. For example, three alternate sides of a regular hexagon then agree with probability tending to \(1/q=1/3\), by duality and symmetry. The proof rests on a theorem about the loops of the model in the whole plane from a recent preprint of OpenAI. It is not yet refereed, and a public audit disputes its proof. We take it as given. A simulation for \(N=3\) and \(q=3\) approaches the formula slowly as the size grows and is not a sharp test of it. We do not treat domains that are not Jordan domains, \(q=4\), the convergence of the interfaces, or rates of convergence.
\end{abstract}

\section{Introduction}

\subsection{Result}

Let \(1\le q<4\). We consider the random-cluster model with cluster weight \(q\) on the square lattice at the critical point \(p_c=\sqrt q/(1+\sqrt q)\) \cite{BDC}, and set
\[
\kappa=\frac{4\pi}{\arccos(-\sqrt q/2)}\in(4,6],\qquad h=\frac{6-\kappa}{2\kappa},\qquad\text{so that}\quad \sqrt q=-2\cos(4\pi/\kappa).
\]

\paragraph{Polygons.} Let \(D\) be a bounded Jordan domain with distinct boundary points \(x_1,\dots,x_{2N}\) in counterclockwise order. The arcs \(A_j=[x_{2j-1},x_{2j}]\), \(1\le j\le N\), will be wired, and the arcs \([x_{2j},x_{2j+1}]\) free. Let \(F\) be the union of the closed free arcs.

On the lattice let \(\delta_n\to0\), and let \(G_n\) be a finite subgraph of \(\delta_n\Z^2\) with disjoint sets of vertices \(W^n_1,\dots,W^n_N\). We say that \((G_n;W^n)\) \emph{approximates} \((D;x)\) if for every \(\eta>0\) and all large \(n\) the following holds.
\begin{enumerate}[label=(A\arabic*)]
\item Every lattice edge contained in \(D\) at distance at least \(\eta\) from \(\partial D\) belongs to \(G_n\), and every vertex of \(G_n\) is within distance \(\eta\) of \(\cl D\).
\item \(W^n_j\) is contained in the \(\eta\)-neighbourhood of \(A_j\).
\item A vertex of \(G_n\) at distance at least \(\eta\) from \(F\) which is an endpoint of a lattice edge not in \(G_n\) belongs to some \(W^n_j\) with \(A_j\) within distance \(\eta\) of it.
\end{enumerate}
The standard example is the graph of all edges enclosed by a simple loop of lattice edges, where the loop converges uniformly to \(\partial D\) together with its marked points, and \(W^n_j\) is the set of vertices on the \(j\)-th arc. A vertex of this graph with a missing edge lies on the loop, so (A3) holds.

\paragraph{Wirings and patterns.} All vertices of \(W^n_j\) are identified. In addition the arcs are joined to each other outside the domain according to a partition \(\rho\) of \(\{1,\dots,N\}\). Any partition is allowed. It need not be planar. Let \(\Prob^\rho_n\) be the critical random-cluster measure on \(G_n\) with these identifications. Let \(\Pi_n\) be the partition of \(\{1,\dots,N\}\) generated by the relations \(j\sim k\) whenever an open path of \(G_n\) joins \(W^n_j\) to \(W^n_k\). It describes the connections inside the domain and does not use \(\rho\).

A \emph{link pattern} is a partition of \(\{1,\dots,2N\}\) into pairs which can be drawn without crossings in the upper half-plane, and \(\LP_N\) is the set of all link patterns. For \(\alpha\in\LP_N\) let \(\pi_\alpha\) be the partition of \(\{1,\dots,N\}\) generated by \(j\sim k\) whenever \(\{2j,2k-1\}\in\alpha\). If \(\alpha\) is the pattern in which the \(2N\) boundary points are connected by the interfaces, then \(\pi_\alpha\) tells which wired arcs are connected. The map \(\alpha\mapsto\pi_\alpha\) is a bijection onto the noncrossing partitions.

\paragraph{Partition functions.} The \emph{pure partition functions} \(\cZ_\alpha(x_1,\dots,x_{2N})>0\), \(x_1<\dots<x_{2N}\), of multiple \(\SLE_\kappa\) are the unique collection of functions which solve the \(2N\) differential equations
\[
\Bigl[\frac\kappa2\,\partial_j^2+\sum_{i\ne j}\Bigl(\frac{2}{x_i-x_j}\,\partial_i-\frac{2h}{(x_i-x_j)^2}\Bigr)\Bigr]\cZ_\alpha=0,
\]
are covariant with weight \(h\) at each point under M\"obius maps, satisfy \(\cZ_\alpha\le\prod_{\{a,b\}\in\alpha}|x_a-x_b|^{-2h}\), and have the asymptotics \(\cZ_\alpha/(x_{j+1}-x_j)^{-2h}\to\cZ_{\alpha\setminus\{j,j+1\}}\) or \(0\) as \(x_j,x_{j+1}\) merge, according to whether \(\{j,j+1\}\in\alpha\) or not, with \(\cZ_\varnothing=1\). See \cite[Section~1.2]{FPW}. We fix a conformal map \(\varphi\colon D\to\Hh\) with \(\varphi(x_1)<\dots<\varphi(x_{2N})\) and write \(\mathring x=(\varphi(x_1),\dots,\varphi(x_{2N}))\). Quotients of partition functions at \(\mathring x\) do not depend on \(\varphi\).

For a partition \(\pi\) let \(|\pi|\) be the number of its blocks, and let \(\pi\vee\rho\) be the finest partition coarser than \(\pi\) and \(\rho\).

\begin{theorem}\label{th:main}
Let \(1\le q<4\), let \((G_n;W^n)\) approximate \((D;x)\), and let \(\rho\) be a partition of \(\{1,\dots,N\}\). Then for every \(\alpha\in\LP_N\)
\begin{equation}\label{eq:main}
\Prob^\rho_n(\Pi_n=\pi_\alpha)\ \longrightarrow\ \frac{q^{|\pi_\alpha\vee\rho|-|\pi_\alpha|/2}\,\cZ_\alpha(\mathring x)}{\sum_{\gamma\in\LP_N}q^{|\pi_\gamma\vee\rho|-|\pi_\gamma|/2}\,\cZ_\gamma(\mathring x)} .
\end{equation}
\end{theorem}

The limits add up to one, so crossing partitions \(\Pi_n\) have probability tending to zero.

Suppose that \(\rho\) is noncrossing, \(\rho=\pi_\beta\) with \(\beta\in\LP_N\). Glue \(\alpha\) to \(\beta\), and let \(\ell(\alpha,\beta)\) be the number of closed loops. By Lemma~\ref{le:loops} below, \eqref{eq:main} becomes
\begin{equation}\label{eq:fpw}
\Prob^{\rho}_n(\Pi_n=\pi_\alpha)\ \longrightarrow\ \frac{\sqrt q^{\,\ell(\alpha,\beta)}\,\cZ_\alpha(\mathring x)}{\cF_\beta(\mathring x)},\qquad \cF_\beta=\sum_{\gamma\in\LP_N}\sqrt q^{\,\ell(\gamma,\beta)}\cZ_\gamma .
\end{equation}
The function \(\cF_\beta\) is also given by an explicit Coulomb gas integral, which is called \(\mathcal G_\beta\) in \cite[(1.5) and Proposition~1.10]{FPW}. For the polygons in \cite{FPW} the \(N\) interfaces between the marked points have the pattern \(\alpha\) if and only if \(\Pi_n=\pi_\alpha\). This is Conjecture~1.3 of Feng, Peltola and Wu \cite{FPW}, for Jordan domains and approximations as above. They prove it for \(q=2\), for a larger class of domains.

\subsection{Status of the input}\label{sec:status}

All results of this paper rest on Theorem~1.1(ii) of the preprint \cite{OAI}: for \(1\le q<4\) the loops of the critical model in the whole plane converge to the nested whole-plane \(\CLE_\kappa\). This preprint has not been refereed. A later preprint from the same release \cite{OAI2} states the same theorem for \(1\le q\le4\). Its proof uses the same disputed estimate (9.7), so it is not an independent confirmation. We take the theorem as given. An AI-assisted check of its proof, which took the published results used there for granted, found several points that need repairs, none of which in our view affects the theorem. The main ones are the proof of Lemma~14.1 there, which is circular in the order in which it is printed, and some steps in Section~9 which are not written out.

A public audit \cite{Jardine}, carried out with AI agents, concludes that the main theorem of \cite{OAI} is not established by the proof as written. It rates this finding critical, and reports that three further AI checks tried to refute it and did not. The objection concerns the power saving in (9.7) of \cite{OAI} (Section~9.3 there, Section~7.3 in the numbering of the audit), which is used to estimate mixed second differences of a certain function. According to the audit, its derivation never uses the differences. The same argument would then also bound the function itself, which contradicts other statements of \cite{OAI}, so that some step would have to be false. We considered this objection, again with AI assistance, and do not agree with it. The function contains two insertions. Each of them is a sum over the position of a marked step on a lattice path which starts at a marked boundary point (called \(p\) there). After taking differences only finitely many positions remain, all far from \(p\), and the path from \(p\) to them carries a plain string. So an insertion then costs only a constant. For the function itself the number of positions is of the order of the inverse mesh size. In the copies which are reflected an odd number of times the text gives no bound for this sum, because there the rule for deforming the path holds only in the other winding expansion. So the argument, as written, does not give a power saving for the function itself. The point is disputed, and all results of the present paper depend on it. Our check does not replace peer review.

We also use theorems on partially explored \(\CLE\) from the preprint \cite{AMY} of Ambrosio, Miller and Yuan. An AI-assisted check of the theorems which we use found points that need repairs, none of which in our view affects them. The other inputs are published. The cascade relation for pure partition functions is stated for one link in \cite{FPW} and proved in the form we need, for \(4<\kappa<8\), in the preprint \cite{FLPW}. We include a short proof for \(4<\kappa\le6\) in the appendix.

\subsection{Percolation}

For \(q=1\) the exterior wiring plays no role, \(\kappa=6\), \(h=0\) and \(\sum_\alpha\cZ_\alpha=1\). So for critical bond percolation on \(\Z^2\)
\[
\Prob_n(\Pi_n=\pi_\alpha)\longrightarrow\cZ_\alpha(\mathring x).
\]
For \(N=2\) this is Cardy's formula \cite{Cardy}, proved by Smirnov \cite{Smirnov} for site percolation on the triangular lattice and stated for \(\Z^2\) in \cite[Theorem~1.2]{OAI}. For \(N=3\) let \(D\) be a regular hexagon and wire three alternate sides. Then the probability that no two of these sides are connected tends to \(0.2887\), the probability that all three are connected has the same limit, and each of the three patterns with exactly two connected sides has the limit \(0.1409\). At \(q=1\) the linear system \eqref{eq:fpw} for the \(\cZ_\alpha\) is degenerate, since \(\cF_\beta=1\) for all \(\beta\). We solved it for \(q=1.02\), \(1.04\) and \(1.08\) and extrapolated to \(q=1\) with a quadratic polynomial. The numbers agree with the prediction tabulated by Flores, Ziff and Simmons \cite{FZS}, who confirmed it by simulations of site percolation on the triangular lattice.

\subsection{Boundary spins of the Potts model}

Let \(q\in\{2,3\}\). In the \(q\)-state Potts model at the critical point a configuration \(\sigma\) of spins in \(\{1,\dots,q\}\) has weight \((1+\sqrt q)^{m(\sigma)}\), where \(m(\sigma)\) is the number of edges with equal spins at the ends. Consider this model on \(G_n\) under the constraint that all spins on \(W^n_j\) are equal, for each \(j\). The common spin \(\sigma_j\) is not prescribed. There is no constraint on the free arcs. Let \(\sep\) be the link pattern \(\{\{1,2\},\{3,4\},\dots\}\), for which \(\pi_{\sep}\) has \(N\) blocks, and \(\tot=\{\{2,3\},\{4,5\},\dots,\{2N,1\}\}\), for which \(\pi_{\tot}\) has one block.

\begin{corollary}\label{co:potts}
Let \(q\in\{2,3\}\) and let \((G_n;W^n)\) approximate \((D;x)\). For all \(c_1,\dots,c_N\in\{1,\dots,q\}\)
\begin{equation}\label{eq:colours}
\Prob_n(\sigma_1=c_1,\dots,\sigma_N=c_N)\longrightarrow\sum_\alpha q^{-|\pi_\alpha|/2}\,\frac{\cZ_\alpha(\mathring x)}{\cF_{\sep}(\mathring x)},
\end{equation}
where the sum is over the \(\alpha\in\LP_N\) such that \(c\) is constant on each block of \(\pi_\alpha\). In particular
\begin{equation}\label{eq:agree}
\Prob_n(\sigma_1=\dots=\sigma_N)\longrightarrow q^{-(N-1)/2}\,\frac{\cF_{\tot}(\mathring x)}{\cF_{\sep}(\mathring x)} .
\end{equation}
If \(D\) has a conformal automorphism which maps \(x_i\) to \(x_{i+1}\) for all \(i\), with \(x_{2N+1}=x_1\), the limit in \eqref{eq:agree} is \(q^{-(N-1)/2}\).
\end{corollary}

For the three-state model in a square with two opposite sides of constant colour, the two colours agree with probability tending to \(1/\sqrt3\approx0.577\). In a regular hexagon with three alternate sides of constant colour, the three colours agree with probability tending to \(1/3\). Both values are cases of \(q^{-(N-1)/2}\). They follow from duality and from the symmetry which exchanges the wired and the free sides, and do not depend on the values of the \(\cZ_\alpha\). For \(N=3\) the limit is \(1/q\). The same holds for every real \(1\le q<4\) in the random-cluster model with separately wired arcs, if the probability that the colours agree is replaced by the mean of \(q^{1-|\Pi_n|}\). If the sides were independent, the values would be \(1/3\) and \(1/9\). Quotients of probabilities in \eqref{eq:colours} are quotients of Potts partition functions with prescribed boundary colours. In the regular hexagon with \(q=3\) the quotient \(Z(1,2,3)/Z(1,1,1)\) of the partition functions with three different and three equal colours tends to \(0.1637\).

\subsection{What is not covered}

\begin{itemize}
\item Conjecture~1.3 of \cite{FPW} allows bounded simply connected domains whose boundary is only locally connected, for example slit domains, and a weaker convergence of the discrete domains. Our argument needs room on both sides of \(\partial D\), and we treat only Jordan domains.
\item We say nothing about \(q=4\).
\item We do not show that the interfaces between the marked points converge \cite[Conjecture~1.1]{FPW}. The theorem is about connections only.
\item There is no rate of convergence.
\item The analogous conjecture for the loop \(O(n)\) model on the hexagonal lattice \cite[Conjecture~1.2]{FLPW} is not addressed and stays open.
\end{itemize}

\subsection{Earlier work and idea of the proof}

For \(N=2\) and \(1\le q<4\) the formula is Proposition~10.1 of \cite{OAI}. The corresponding law for \(\CLE\) was found by Miller and Werner \cite{MW}. For \(q=2\) and all \(N\) it is proved in \cite{FPW}, and the limit of the interfaces for separately wired arcs was found by Izyurov \cite{Izy}. For percolation on the triangular lattice and \(N\ge3\) the result is credited in \cite{FLPW} to a paper of Feng, Peltola and Wu in preparation. Formulas for polygons were predicted and tested by Flores, Simmons, Kleban and Ziff \cite{FSK,FSKZ}. Beffara, Peltola and Wu \cite{BPW} characterized the law of several curves with a fixed connection pattern, and obtained from it the convergence of several interfaces in the critical Ising, FK-Ising and percolation models. Feng, Peltola and Wu write in the abstract of \cite{FPW} that, given the convergence of interfaces, the formulas for other values of \(q\) could be verified similarly with relatively minor technical work. Theorem~1.1(i) of \cite{OAI} states the convergence of one interface for \(1\le q<4\), so the formula was to be expected also along that route. We do not follow it. The proof below uses only the convergence of the loops in the whole plane and does not need the convergence of any interface in \(D\).

The idea is to cut polygons out of the plane by loops. A slightly deformed copy \(V\) of \(D\) is fixed. We reveal the plane configuration outside \(V\) and follow all loops which enter \(V\) until they reach a slightly smaller domain \(U\). With positive probability exactly \(2N\) ends of loops reach \(U\), one near each marked point, and they are paired outside as in \(\sep\). Then the unexplored part is a random-cluster model in a random polygon with \(N\) separately wired arcs. The limit of its connection pattern is known from the continuum: it is the pattern of a partially explored \(\CLE\) \cite{AMY}. Its law was conjectured in \cite{AMY}, and we prove the formula in the appendix. The events that the pattern is at least \(\pi\) are increasing. If \(V\) is pushed inside \(D\) along the wired arcs and outside \(D\) along the free arcs, connections in the random polygon are easier than in \(D\), and if it is pushed the other way they are harder. So the probability in \(D\) is squeezed between two limits, which agree as the deformation tends to zero. The idea to compare a domain with domains cut out of the plane by loops was used in \cite{PeiJ} for free boundary conditions.

Section~\ref{sec:reduce} reduces the theorem to separately wired arcs and increasing events. Section~\ref{sec:compare} contains the comparison lemma. Section~\ref{sec:explore} describes the exploration. Section~\ref{sec:positive} shows that the good event has positive probability. Sections~\ref{sec:limit} and~\ref{sec:end} pass to the limit. Section~\ref{sec:sim} reports the simulation.

\section{Inputs}\label{sec:inputs}

For a finite graph, a partition \(\xi\) of some of its vertices gives the random-cluster measure in which vertices of the same class are identified. We use the domain Markov property, positive association, and the monotonicity in \(\xi\) for \(q\ge1\) \cite{Grimmett}. The dual lattice has a vertex at the centre of each cell. The dual edge \(e^*\) crosses \(e\) and is called open if \(e\) is closed. At \(p_c\) the dual model is again critical with the same \(q\). Let \(\phi\) be the critical measure on \(\delta_n\Z^2\) in the plane. It is unique, so the dual configuration has the law of \(\phi\) shifted by \((\delta_n/2,\delta_n/2)\), and all loops are finite \cite{DST,OAI}.

\begin{enumerate}[label=(I\arabic*)]
\item\label{I:oai} \cite[Theorem~1.1(ii)]{OAI} The collection \(\Gamma_n\) of all loops of \(\phi\) converges in law to the nested whole-plane \(\CLE_\kappa\) \(\Gamma\). The distance of two collections is at most \(\varepsilon\) if there is a bijection between parts of them such that matched loops have uniform distance at most \(\varepsilon\), up to reparametrization, and all unmatched loops have diameter at most \(\varepsilon\), in the spherical metric. The infimum \(d\) of these \(\varepsilon\) is not a metric, but \(d(\Gamma_0,\Gamma_m)\le2\sum_id(\Gamma_{i-1},\Gamma_i)\) for every finite chain. To see this, follow a loop of \(\Gamma_0\) along the chain, with matchings that are optimal up to an arbitrarily small error. If it is matched in every step, it moves by at most the sum. If it is first unmatched in step \(i\), its diameter is at most \(d(\Gamma_{i-1},\Gamma_i)+2\sum_{l<i}d(\Gamma_{l-1},\Gamma_l)\). The same holds from the other end. Hence \(\inf\sum_id(\Gamma_{i-1},\Gamma_i)\) over all finite chains from \(\Gamma\) to \(\Gamma'\) is a metric which lies between \(\frac12d\) and \(d\). It is separable, because finite collections of loops from a countable dense set are dense. So Skorokhod's theorem \cite[Theorem~6.7]{Billingsley} applies, and we can assume that \(\Gamma_n\to\Gamma\) almost surely, in the sense that \(d(\Gamma_n,\Gamma)\to0\).
\item\label{I:rsw} \cite[Theorem~1.2]{DMT} For every \(M\) there is \(c>0\) such that a discrete quad of extremal distance at most \(M\) is crossed by an open path with probability at least \(c\), for all boundary conditions. The same holds for dual-open paths.
\item\label{I:gmq} \cite[Lemma~2.9]{GMQ} Trace the loops of \(\Gamma\) by the exploration towards a point \(o\), and let \(\gamma\) be the first loop around \(o\) which is completed after time \(t_0\). Given \(\gamma\) and the loops outside, the loops in the component \(D^*\) of \(\C\setminus\gamma\) which contains \(o\) form a nested \(\CLE_\kappa\) in \(D^*\). As \(t_0\to-\infty\), the probability that \(D^*\) contains a given compact set tends to one, by scale invariance.
\item\label{I:amy} \cite[Theorems~1.3, 1.6 and 1.12]{AMY} See Section~\ref{sec:end} and the appendix.
\item\label{I:cascade} Facts about two chords, \cite[Propositions~3.6 and 6.10 of the arXiv version]{Wu}, and the uniqueness theorem of Flores and Kleban for the differential equations of the pure partition functions, \cite[Lemma~1]{FK}, \cite[Theorem~2.6]{FPW}. They are used only in the appendix.
\end{enumerate}

\section{Reduction}\label{sec:reduce}

\begin{lemma}\label{le:loops}
For \(\alpha,\beta\in\LP_N\), \(\ell(\alpha,\beta)=2|\pi_\alpha\vee\pi_\beta|-|\pi_\alpha|-|\pi_\beta|+N\).
\end{lemma}

\begin{proof}
Take a disk inside for each block of \(\pi_\alpha\) and a disk outside for each block of \(\pi_\beta\), and glue them along the \(N\) arcs. This gives a surface \(S\) in the sphere with Euler characteristic \(|\pi_\alpha|+|\pi_\beta|-N\). It has \(|\pi_\alpha\vee\pi_\beta|\) components, and its boundary consists of the \(\ell(\alpha,\beta)\) loops. Each component is a sphere with holes, so the Euler characteristic is also \(2|\pi_\alpha\vee\pi_\beta|-\ell(\alpha,\beta)\).
\end{proof}

Let \(\Prob_n\) be the measure in which the arcs are wired separately, that is, \(\rho\) has \(N\) blocks. Joining the arcs by \(\rho\) lowers the number of clusters by \(|\Pi_n|-|\Pi_n\vee\rho|\). So for every partition \(\pi\)
\begin{equation}\label{eq:rewire}
\Prob^\rho_n(\Pi_n=\pi)=\frac{q^{|\pi\vee\rho|-|\pi|}\,\Prob_n(\Pi_n=\pi)}{\sum_{\pi'}q^{|\pi'\vee\rho|-|\pi'|}\,\Prob_n(\Pi_n=\pi')} .
\end{equation}
This identity is exact in finite volume. Suppose that \eqref{eq:main} holds for separately wired arcs. Then \(\Prob_n(\Pi_n=\pi_\alpha)\) converges to a constant times \(q^{|\pi_\alpha|/2}\cZ_\alpha(\mathring x)\), and \eqref{eq:rewire} gives \eqref{eq:main} for \(\rho\).

For a partition \(\pi\), crossing or not, \(\{\Pi_n\ge\pi\}\) is the event that \(\Pi_n\) is coarser than \(\pi\) or equal to it. It is increasing. Put
\begin{equation}\label{eq:p}
p_\pi(D;x)=\sum_{\alpha:\,\pi_\alpha\ge\pi}\sqrt q^{\,|\pi_\alpha|}\cZ_\alpha(\mathring x)\Big/\sum_{\gamma}\sqrt q^{\,|\pi_\gamma|}\cZ_\gamma(\mathring x).
\end{equation}
In Sections~\ref{sec:compare} to~\ref{sec:end} we show that
\begin{equation}\label{eq:goal}
\Prob_n(\Pi_n\ge\pi)\longrightarrow p_\pi(D;x)\qquad\text{for every partition }\pi .
\end{equation}
By M\"obius inversion on the lattice of all partitions this gives the limit of \(\Prob_n(\Pi_n=\pi)\) for every \(\pi\), and hence \eqref{eq:main} for separately wired arcs. In particular the limit is zero for crossing \(\pi\).

\begin{proof}[Proof of Corollary~\ref{co:potts}]
Contract each \(W^n_j\) to a point. The constrained model is the Potts model on the contracted graph, and its random-cluster representation is \(\Prob_n\) \cite{ES}. Given the clusters, their colours are independent and uniform. So the left side of \eqref{eq:colours} is the sum of \(q^{-|\pi|}\Prob_n(\Pi_n=\pi)\) over the \(\pi\) such that \(c\) is constant on the blocks. By Theorem~\ref{th:main} and \(\ell(\alpha,\sep)=|\pi_\alpha|\) this gives \eqref{eq:colours}. Summing over the \(q\) constant \(c\), the limit in \eqref{eq:agree} is \(\sum_\alpha q^{1-|\pi_\alpha|/2}\cZ_\alpha/\cF_{\sep}\). By Lemma~\ref{le:loops}, \(\ell(\alpha,\tot)=N+1-|\pi_\alpha|\), so the sum is \(q^{-(N-1)/2}\cF_{\tot}/\cF_{\sep}\). The pure partition functions are covariant under cyclic relabelling of the points, by their uniqueness. The relabelling \(i\mapsto i+1\) maps \(\sep\) to \(\tot\). So in the symmetric case the two functions agree.
\end{proof}

\section{Comparison of wired graphs}\label{sec:compare}

A \emph{wired graph} is a finite subgraph \(G=(\mathcal V,\mathcal E)\) of the lattice with disjoint sets \(W_1,\dots,W_N\subset\mathcal V\), each of them wired and not joined to each other. The partition \(\Pi\) is defined as before, and \(\Prob\) is the critical random-cluster measure.

\begin{lemma}\label{le:compare}
Let \((G^1,W^1)\) and \((G^2,W^2)\) be wired graphs, and suppose that there are disjoint sets \(T_1,\dots,T_N\subset\mathcal V^2\) such that
\begin{enumerate}[label=(\alph*)]
\item \(W^2_j\subset T_j\),
\item every edge in \(\mathcal E^2\setminus\mathcal E^1\) has both endpoints in one \(T_j\),
\item \(T_j\cap\mathcal V^1\subset W^1_j\).
\end{enumerate}
Then \(\Prob^2(\Pi^2\ge\pi)\le\Prob^1(\Pi^1\ge\pi)\) for every partition \(\pi\).
\end{lemma}

\begin{proof}
Let \(\mathcal E^c=\mathcal E^1\cap\mathcal E^2\), and let \(\Pi^c\) be the partition generated by the open paths of \(\mathcal E^c\) between the sets \(W^1_j\).

We first show that \(\Pi^2\le\Pi^c\). Take an open path of \(G^2\) from \(W^2_j\) to \(W^2_k\) with \(j\ne k\). By (a) it starts in \(T_j\) and ends in \(T_k\). Consider a piece of the path which starts in some \(T_l\), ends in some \(T_m\) with \(m\ne l\), and visits no \(T\) in between. None of its edges has both endpoints in one of the sets \(T\), so by (b) all of them are in \(\mathcal E^c\). Its ends are in \(\mathcal V^1\), so by (c) they are in \(W^1_l\) and \(W^1_m\). Hence \(l\sim m\) in \(\Pi^c\). Following the path from \(T_j\) to \(T_k\) we get \(j\sim k\) in \(\Pi^c\).

Now condition \(\Prob^2\) on the states of \(\mathcal E^2\setminus\mathcal E^1\). The law on \(\mathcal E^c\) is a random-cluster measure with some boundary partition. By (a) and (b) it identifies only vertices in a common \(T_j\), and by (c) these lie in \(W^1_j\). Condition \(\Prob^1\) on the states of \(\mathcal E^1\setminus\mathcal E^2\). The boundary partition on \(\mathcal E^c\) then identifies at least all vertices in \(W^1_j\), for each \(j\). By monotonicity the first law on \(\mathcal E^c\) is dominated by the second. The event \(\{\Pi^c\ge\pi\}\) is increasing, so \(\Prob^2(\Pi^2\ge\pi)\le\Prob^2(\Pi^c\ge\pi)\le\Prob^1(\Pi^c\ge\pi)\le\Prob^1(\Pi^1\ge\pi)\).
\end{proof}

\section{Exploring the plane model}\label{sec:explore}

\subsection{Shapes}

By the theorem of Schoenflies there is a homeomorphism \(H\) of the sphere \(\sph\) with \(H(\infty)=\infty\) which maps \(D\) onto the unit disk. Write \(H(z)=\varrho e^{i\theta}\) and \(H(x_i)=e^{i\theta_i}\). Let \(\varepsilon>0\) be small compared with the gaps \(\theta_{i+1}-\theta_i\). We use two \(2\pi\)-periodic profiles \(g\), linear where nothing is said. See Figure~\ref{fig:shapes}.

\emph{Easier shape.} \(g=1-2\varepsilon\) on \([\theta_{2j-1}-\varepsilon,\theta_{2j}+\varepsilon]\) and \(g=1+2\varepsilon\) on \([\theta_{2j}+2\varepsilon,\theta_{2j+1}-2\varepsilon]\). Put \(J_{2j}=(\theta_{2j}+3\varepsilon,\theta_{2j}+4\varepsilon)\) and \(J_{2j-1}=(\theta_{2j-1}-4\varepsilon,\theta_{2j-1}-3\varepsilon)\).

\emph{Harder shape.} \(g=1+2\varepsilon\) on \([\theta_{2j-1}+2\varepsilon,\theta_{2j}-2\varepsilon]\) and \(g=1-3\varepsilon\) on \([\theta_{2j}-\varepsilon,\theta_{2j+1}+\varepsilon]\). Put \(J_{2j}=(\theta_{2j}-4\varepsilon,\theta_{2j}-3\varepsilon)\) and \(J_{2j-1}=(\theta_{2j-1}+3\varepsilon,\theta_{2j-1}+4\varepsilon)\).

For either shape let \(s(z)=2(\varrho-g(\theta))/\varepsilon\) and \(U^t=\{s<t\}\), a Jordan domain for \(|t|\le2\). Fix \(0<t<\frac14\) and \(\frac34<t'<1\), and put \(U=U^t\) and \(V=U^{t'}\). The \emph{\(k\)-th cell} is \(N_k=\{\theta\in J_k,\ -\frac12<s<\frac32\}\). In the cells \(g=1+2\varepsilon\), so they have positive distance from \(\cl D\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.18]
\newcommand{\markpts}{\foreach \a/\n in {0/1,60/2,120/3,180/4,240/5,300/6}{\fill (\a:2) circle (1.6pt);\node at (\a:1.42) {\small \(x_{\n}\)};}
\foreach \r in {0,120,240}{\draw[ink,line width=1.6pt] (\r:2) arc (\r:\r+60:2);\draw[black!45] (\r+60:2) arc (\r+60:\r+120:2);}}
\begin{scope}
\foreach \r in {0,120,240}{
\fill[cellc] (\r+78:2.16) arc (\r+78:\r+84:2.16) -- (\r+84:2.56) arc (\r+84:\r+78:2.56) -- cycle;
\fill[cellc] (\r+96:2.16) arc (\r+96:\r+102:2.16) -- (\r+102:2.56) arc (\r+102:\r+96:2.56) -- cycle;}
\markpts
\foreach \s/\st in {0/solid,0.13/dashed}{
\draw[dualc,\st] plot[domain=-6:66,samples=30] (\x:1.7+\s) -- plot[domain=72:108,samples=20] (\x:2.3+\s) -- plot[domain=114:186,samples=30] (\x:1.7+\s) -- plot[domain=192:228,samples=20] (\x:2.3+\s) -- plot[domain=234:306,samples=30] (\x:1.7+\s) -- plot[domain=312:348,samples=20] (\x:2.3+\s) -- cycle;}
\node at (0,0) {easier};
\end{scope}
\begin{scope}[xshift=6.1cm]
\foreach \r in {0,120,240}{
\fill[cellc] (\r+36:2.16) arc (\r+36:\r+42:2.16) -- (\r+42:2.56) arc (\r+42:\r+36:2.56) -- cycle;
\fill[cellc] (\r+18:2.16) arc (\r+18:\r+24:2.16) -- (\r+24:2.56) arc (\r+24:\r+18:2.56) -- cycle;}
\markpts
\foreach \s/\st in {0/solid,0.13/dashed}{
\draw[dualc,\st] plot[domain=12:48,samples=20] (\x:2.3+\s) -- plot[domain=54:126,samples=30] (\x:1.65+\s) -- plot[domain=132:168,samples=20] (\x:2.3+\s) -- plot[domain=174:246,samples=30] (\x:1.65+\s) -- plot[domain=252:288,samples=20] (\x:2.3+\s) -- plot[domain=294:366,samples=30] (\x:1.65+\s) -- cycle;}
\node at (0,0) {harder};
\end{scope}
\end{tikzpicture}
\caption{The two shapes for \(N=3\) in the coordinates of \(H\). The circle is \(\partial D\), with the wired arcs drawn thick. Solid: \(\partial U\). Dashed: \(\partial V\). The cells, in which the ends of the explored strands have to lie, are shaded.}
\label{fig:shapes}
\end{figure}

For the easier shape \(\cl V\) is disjoint from all arcs \(A_j\), and \(\cl D\setminus U\) is the union of disjoint compact sets \(M_1,\dots,M_N\) with \(A_j\subset M_j\), where \(M_j\) lies over an interval of \(\theta\) strictly between \(J_{2j-1}\) and \(J_{2j}\).

For the harder shape \(\cl V\cap\partial D\) is a compact subset of the union of the open arcs \(A_j\). The set \(\cl V\setminus D\) is the union of sets \(L_1,\dots,L_N\) with disjoint closures, and \(\cl{L_j}\cap\partial D\) lies in the open arc \(A_j\). The part of \(\cl V\setminus U\) with \(\theta\) between \(J_{2j-1}\) and \(J_{2j}\), cells included, lies in \(L_j\) and has positive distance from \(\cl D\).

\subsection{Tiles and strands}

A \emph{tile} is a square whose diagonals are an edge \(e\) and its dual edge \(e^*\). It has two primal and two dual corners. Exactly one diagonal is open. A \emph{tile side} joins a primal and a dual vertex. The loops cross each tile side once, at its midpoint, and never cross an open diagonal. An open diagonal cuts the tile into two \emph{half tiles}, and each of them contains one strand of a loop.

Let \(U_n\subset V_n\) be closed disks bounded by simple closed curves of tile sides, such that \(\partial U_n\subset\{|s-t|<\eta_n\}\) and \(\partial V_n\subset\{|s-t'|<\eta_n\}\) with \(\eta_n\to0\).

\subsection{The exploration and the good event}

Let \(\Gamma_n\) be the collection of all loops of the plane model \(\phi\). A \emph{segment} is a maximal arc of a loop which avoids the interior of \(U_n\) and meets the complement of \(V_n\). A segment of a loop that meets the interior of \(U_n\) has two \emph{ends}, at midpoints of tile sides of \(\partial U_n\). We call these tile sides the \emph{tips}. For an end \(z\) let \(c(z)\) be the part of the segment from its last visit outside \(V_n\) to \(z\).

The \emph{good event} \(\mathcal G_n\) is the event that there are exactly \(N\) segments with ends, and their ends can be named \(z_1,\dots,z_{2N}\) such that \(c_k:=c(z_k)\subset N_k\) for all \(k\), and \(z_{2j-1},z_{2j}\) are the ends of one segment \(S_j\) for all \(j\). On \(\mathcal G_n\) the remaining arcs of the loops, the \emph{inner strands}, pair the ends according to a link pattern \(\alpha^*_n\). Both \(\mathcal G_n\) and \(\alpha_n^*\) are functions of the loop collection alone. No colours enter.

\emph{Exploration.} Reveal all tiles outside \(V_n\). Follow every strand which enters \(V_n\) until it leaves \(V_n\) or reaches a tip, and reveal the tiles on its way. No tile in \(U_n\) is revealed. Let \(\mathcal R_n\) be the information revealed. It determines \(\mathcal G_n\).

\subsection{Colours}\label{sec:colours}

On \(\mathcal G_n\) the curves \(c_1,\dots,c_{2N}\) are disjoint crosscuts of the annulus \(V_n\setminus U_n\). Let \(Y_k\) be the sector between \(c_k\) and \(c_{k+1}\), with indices modulo \(2N\), and \(a_k\) the arc of \(\partial U_n\) between the tips at \(z_k\) and \(z_{k+1}\).

\emph{The two end vertices of \(a_k\) have the same colour.} From each tile side of \(a_k\) a strand leaves \(U_n\). It is not part of a segment with ends, so it returns to \(\partial U_n\) without leaving \(V_n\). It cannot cross any \(c_l\), so it returns to \(a_k\). Hence \(a_k\) has an even number of tile sides. The colours alternate along \(a_k\), which proves the claim.

The two vertices of a tip have different colours. So the colours at the ends of \(a_1,a_2,\dots\) alternate. Either all \(a_{2j-1}\) have primal end vertices, or all of them have dual end vertices. We call these events \(\mathcal G_n^{\mathrm{pr}}\) and \(\mathcal G_n^{\mathrm{du}}\).

The dual configuration has the law of \(\phi\) shifted by \((\delta_n/2,\delta_n/2)\) and the same loops. The graphs \(G_n\) shifted by this vector still approximate \((D;x)\) and carry the shifted measure \(\Prob_n\). So all that we prove on \(\mathcal G_n^{\mathrm{pr}}\) for the primal configuration holds on \(\mathcal G_n^{\mathrm{du}}\) for the dual one. \emph{In the rest of this section we assume \(\mathcal G_n^{\mathrm{pr}}\).} The sectors \(Y_{2j-1}\) are then called primal, and the sectors \(Y_{2j}\) dual.

\subsection{The unexplored domain}\label{sec:omega}

Let \(B\) be the union of the open diagonals of all revealed tiles and the \(2N\) tips, and let \(\Omega\) be the component of \(\C\setminus B\) which contains the interior of \(U_n\).

\begin{lemma}\label{le:omega}
\begin{enumerate}[label=(\roman*)]
\item \(\Omega\) contains no point of an explored strand, and \(\Omega\subset V_n\). If the interior of an unrevealed tile meets \(\Omega\), it is contained in \(\Omega\).
\item Let \(\omega^0\) and \(\omega^1\) be the configurations obtained from the revealed one by declaring all unrevealed tiles dual-open and primal-open, respectively. For a path in \(\Omega\) which avoids vertices, the dual end vertices of all tile sides which it crosses are connected by dual-open paths of \(\omega^0\) in the tiles visited. The same holds for primal end vertices in \(\omega^1\).
\item If the open diagonal of a revealed tile is dual, then no half tile of this tile lies in \(\Omega\cap Y_{2j-1}\), for any \(j\). If it is primal, then none lies in \(\Omega\cap Y_{2j}\).
\item \(\sph\setminus\Omega\) is connected, so \(\Omega\) is simply connected.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The interior of an unrevealed tile does not meet \(B\), which gives the last claim. Consider the half tiles visited by an explored arc between two ends, or by a loop which is explored completely. Consecutive half tiles are joined through tile sides, and the only other tile sides on their boundary are tips. So their union, a \emph{corridor}, is separated from the rest of \(\C\setminus B\) by \(B\). At a tile corner \(v\notin B\) of a corridor nothing else meets it: no tile side at \(v\) is a tip, so the strand passes through all four tiles around \(v\). A corridor does not contain the interior of \(U_n\), so it is disjoint from \(\Omega\). All strands outside \(V_n\) are explored, so \(\Omega\subset V_n\).

It follows that \(\Omega\) is made of interiors of unrevealed tiles and of unexplored half tiles of revealed tiles in \(V_n\setminus U_n\), joined through tile sides.

(ii) Two sides of an unrevealed tile have dual end vertices which agree or are joined by its dual diagonal, which is open in \(\omega^0\). The two sides of a half tile have the same dual end vertex, or their dual end vertices are the ends of its open dual diagonal. The other colour is the same.

(iii) The exploration is the same for \(\omega^0\), so Section~\ref{sec:colours} applies to it. Suppose that a revealed tile has the open diagonal \(e^*\) and that the half tile on one side of \(e^*\) lies in \(\Omega\cap Y_{2j-1}\). As the tile was revealed, the strand in the other half is explored. Follow it backwards until it comes from outside \(V_n\). Along it there is a dual-open path from \(e^*\) to \(\partial V_n\). On the other side go in \(\Omega\) from the half tile to the interior of \(U_n\) and stop at the first crossing of \(\partial U_n\). As \(\Omega\) avoids the curves \(c_l\), this crossing is through a tile side of \(a_{2j-1}\). By (ii), \(\omega^0\) contains a dual-open path \(Q\) from \(\partial V_n\) to a dual vertex \(w\) of \(a_{2j-1}\). Cut \(Q\) at its first visit to \(\partial U_n\). No strand crosses \(Q\), so \(Q\) lies in the closed sector \(Y_{2j-1}\) and divides it. The part of \(a_{2j-1}\) from its first vertex, which is primal, to \(w\) has an odd number of tile sides. In \(\omega^0\) the strands which leave \(U_n\) through these sides return to \(\partial U_n\) without crossing \(Q\) or \(c_{2j-1}\). So they pair these sides, a contradiction. For the other colour use \(\omega^1\).

(iv) Behind each point of \(\partial\Omega\), which lies on a revealed diagonal or a tip, there is a corridor. Its closure lies in \(\sph\setminus\Omega\) and leads to \(\partial V_n\). The set \(\sph\setminus\Int V_n\) is connected and contained in \(\sph\setminus\Omega\). So \(\sph\setminus\Omega\) is connected.
\end{proof}

Since \(\Omega\) is simply connected and \(\partial\Omega\) is a finite union of segments, one closed walk traces \(\partial\Omega\). It passes each tip once, since one side of a tip belongs to \(\Omega\) and the other to a corridor. So it consists of the tips and \(2N\) pieces \(\partial_1,\dots,\partial_{2N}\), where \(\partial_k\) joins the tips at \(z_k\) and \(z_{k+1}\). A curve in \(\Omega\) which follows \(\partial_k\) closely stays in \(Y_k\) or in \(U_n\) near \(a_k\), because \(\Omega\) avoids the curves \(c_l\). By Lemma~\ref{le:omega}(iii), \(\partial_{2j-1}\) consists of open edges, consecutive ones sharing a vertex, and \(\partial_{2j}\) of open dual edges. Let
\[
W^*_j=\text{the set of primal vertices on }\partial_{2j-1}.
\]
It is connected by revealed open edges. Let \(G^*\) be the graph of all edges whose tiles are unrevealed and lie in \(\Omega\), with the vertices in the sets \(W^*_j\) added, and let \(\Prob^*\) be the measure of the wired graph \((G^*,W^*)\), with \(\Pi^*\) its partition.

\begin{lemma}\label{le:law}
On \(\mathcal G^{\mathrm{pr}}_n\) the conditional law of the states of \(G^*\) given \(\mathcal R_n\) is \(\Prob^*\), and \(\Pi^*=\pi_{\alpha^*_n}\).
\end{lemma}

\begin{proof}
Given the states of all tiles outside \(\Omega\), the states of \(G^*\) have a random-cluster law whose boundary partition is given by the open connections outside \(G^*\). A primal vertex on \(\partial\Omega\) lies on some \(\partial_{2j-1}\), because the only primal vertices on a piece \(\partial_{2j}\) are its end vertices, if any. So the vertices of \(G^*\) on \(\partial\Omega\) are those in the sets \(W^*_j\). All revealed edges at a vertex inside \(\Omega\) are closed, so it is not connected to anything outside \(G^*\). Vertices in the same \(W_j^*\) are connected. For \(j\ne k\) the sets \(W^*_j\) and \(W^*_k\) are not connected outside \(G^*\): the segment \(S_j\) with its two tips is a crosscut of \(\sph\setminus\Omega\) which separates \(\partial_{2j-1}\) from all other pieces, and no open path crosses it. In the plane there is no infinite cluster of either colour, so the conditional law is that of \((G^*,W^*)\).

The inner strands are \(N\) disjoint crosscuts of \(\Omega\) which join the tips according to \(\alpha^*_n\). If \(\{2j,2k-1\}\in\alpha_n^*\), then the open path along this strand leads from \(W^*_j\) to \(W^*_k\) and consists of edges of \(G^*\) and of edges in the pieces \(\partial_{2l-1}\). So \(j\sim k\) in \(\Pi^*\). If \(j\) and \(k\) are in different blocks of \(\pi_{\alpha^*_n}\), an inner strand separates \(\partial_{2j-1}\) from \(\partial_{2k-1}\) in \(\Omega\), and \(j\not\sim k\).
\end{proof}

\subsection{Comparison with the polygon}

\begin{proposition}\label{pr:compare}
Fix the shape, \(t\) and \(t'\). For all large \(n\) and every partition \(\pi\),
\begin{align}
\Prob_n(\Pi_n\ge\pi)\,\phi(\mathcal G_n)&\le\phi(\mathcal G_n,\ \pi_{\alpha^*_n}\ge\pi)&&\text{for the easier shape,}\label{eq:easier}\\
\Prob_n(\Pi_n\ge\pi)\,\phi(\mathcal G_n)&\ge\phi(\mathcal G_n,\ \pi_{\alpha^*_n}\ge\pi)&&\text{for the harder shape.}\label{eq:harder}
\end{align}
\end{proposition}

\begin{proof}
By Section~\ref{sec:colours} and Lemma~\ref{le:law} it is enough to show that on \(\mathcal G_n^{\mathrm{pr}}\) the probability \(\Prob_n(\Pi_n\ge\pi)\) is at most, respectively at least, \(\Prob^*(\Pi^*\ge\pi)\). We use Lemma~\ref{le:compare}. Let \(\eta\) be small compared with the distances of the sets that occur.

\emph{Easier shape.} Let \(G^1=G^*\) and \(G^2=G_n\). Let \(T_j\) be the set of vertices \(v\) of \(G_n\) within \(\eta\) of \(M_j\) such that \(v\) is not a vertex of \(G^*\) or \(v\in\bigcup_lW^*_l\).

(c) A vertex of \(W^*_l\) within \(\eta\) of \(M_j\) lies on \(\partial_{2l-1}\) and so in the closure of \(Y_{2l-1}\). The curves \(c_k\) are in the cells, and \(M_j\) lies strictly between the cells \(2j-1\) and \(2j\). So \(l=j\).

(a) By (A2) the set \(W^n_j\) is within \(\eta\) of \(A_j\subset M_j\). It lies outside \(V_n\), so it contains no vertex of \(G^*\).

(b) Let \(e\) be an edge of \(G_n\) which is not in \(G^*\). All tiles in \(U_n\) are in \(\Omega\), so by (A1) \(e\) is within \(\eta\) of \(\cl D\setminus U\), and hence of exactly one \(M_j\). Let \(v\) be an endpoint of \(e\) which is a vertex of \(G^*\). If \(v\in B\), then \(v\in\partial\Omega\) and \(v\) belongs to some \(W^*_l\). If \(v\notin B\), then \(\Omega\) contains a neighbourhood of \(v\). The tile of \(e\) is then not unrevealed, since \(e\) would be in \(G^*\). So it is revealed, \(e\) is closed, and the half tile at \(v\) lies in \(\Omega\). A revealed tile which meets \(\Omega\) lies in \(V_n\setminus U_n\), and this one is near \(M_j\), so the half tile lies in \(Y_{2j-1}\). This contradicts Lemma~\ref{le:omega}(iii). Hence both endpoints of \(e\) are in \(T_j\).

\emph{Harder shape.} Let \(G^1=G_n\) and \(G^2=G^*\). The set \(W^*_j\) lies in the closure of \(Y_{2j-1}\), so it is within \(o(1)\) of the part of \(L_j\) between the cells \(2j-1\) and \(2j\) and has positive distance from \(\cl D\). Let \(T_j\) be the union of \(W^*_j\) and the set of endpoints of all edges of \(G^*\) which are not in \(G_n\) and lie within \(\eta\) of \(L_j\).

(a) is clear. (b) Let \(e\) be an edge of \(G^*\) which is not in \(G_n\). It lies in \(V_n\). By (A1) it is within \(\eta\) of \(\cl V\setminus D\) if \(n\) is large, and hence of exactly one \(L_j\). (c) Let \(v\in T_j\) be a vertex of \(G_n\). By (A1) it is within \(o(1)\) of \(\cl D\), so \(v\notin W^*_j\). So \(v\) is an endpoint of a lattice edge which is not in \(G_n\), and it is within \(\eta\) of \(L_j\). The set \(\cl{L_j}\cap\cl D\) has positive distance from \(F\). By (A3), \(v\in W^n_j\).
\end{proof}

\section{The good event has positive probability}\label{sec:positive}

\begin{proposition}\label{pr:positive}
For fixed shape, \(t\) and \(t'\) there is \(c>0\) such that \(\phi(\mathcal G_n)\ge c\) for all large \(n\). This also holds if the cells are replaced by slightly smaller ones.
\end{proposition}

\paragraph{Crossings.} Let \(Q\subset Q'\) be closed topological quads with the same lateral sides, where \(Q'\) is longer than \(Q\) at both ends. Then for large \(n\) and any states outside \(Q'\), with probability at least \(c(Q,Q')>0\) an open path in \(Q'\) crosses \(Q\) from end to end. To see this, join the two parts of \(Q'\setminus Q\) by a polygonal path in the interior of \(Q'\) and take a thin polygonal strip around it. Discrete quads along the strip have bounded extremal distance, so \ref{I:rsw} gives a lengthwise crossing of the strip, and this path crosses \(Q\). The same holds for dual-open paths. All strips below can be made a little longer, so we can use this for them. There is a finite number of strips, all fixed.

\paragraph{Geometry.} See Figure~\ref{fig:cell}. For each \(j\) choose a simple arc \(S^\circ_j\) from cell \(2j-1\) to cell \(2j\). In these cells it is radial, from \(s=-\frac14\) to \(s=\frac54\). In between it runs in \(\{s>1\}\) along \(A_j\), so that the arcs \(S_j^\circ\) are disjoint. Let \(\cT_j\) be a thin closed strip around \(S_j^\circ\), with ends at \(s=-\frac14\) and inside the two cells where \(s<\frac54\). Cut it lengthwise into three strips \(T_j\), \(\mathrm{Mid}_j\), \(T^*_j\), with \(S_j^\circ\) in \(\mathrm{Mid}_j\) and \(T_j\) on the side of the sector between the cells \(2j-1\) and \(2j\). Consider the bands
\[
\begin{aligned}
b_0&=\{0.30\le s\le0.35\},&\quad b_1&=\{0.40\le s\le0.45\},\\
b_2&=\{0.50\le s\le0.55\},&b_3&=\{0.60\le s\le0.65\}.
\end{aligned}
\]
They lie between \(U_n\) and the complement of \(V_n\). For \(k\in\{2j-1,2j\}\) write \(T_k\), \(\mathrm{Mid}_k\), \(T^*_k\) for the parts of the three strips in the \(k\)-th cell. The annulus \(b_0\) is the union of the boxes \(\mathrm{Mid}_k\cap b_0\), of boxes \(Z_j\) from \(\mathrm{Mid}_{2j-1}\) to \(\mathrm{Mid}_{2j}\), which contain \(T_{2j-1}\cap b_0\) and \(T_{2j}\cap b_0\), and of boxes \(Z_j^*\) from \(\mathrm{Mid}_{2j}\) to \(\mathrm{Mid}_{2j+1}\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.55cm,y=6.1cm]
\foreach \a/\b/\n in {0.30/0.35/0,0.40/0.45/1,0.50/0.55/2,0.60/0.65/3}{\fill[cellc!60] (-1.6,\a) rectangle (4.6,\b);\node[right] at (4.65,{(\a+\b)/2}) {\small \(b_{\n}\)};}
\foreach \x in {0,1,2,3}{\draw[black!55] (\x,0.08) -- (\x,0.93);}
\draw[dualc] (-1.6,0.2) -- (4.6,0.2) node[right] {\small \(\partial U\)};
\draw[dualc,dashed] (-1.6,0.82) -- (4.6,0.82) node[right] {\small \(\partial V\)};
\node at (0.5,0.985) {\small \(T_k\)};\node at (1.5,0.985) {\small \(\mathrm{Mid}_k\)};\node at (2.5,0.985) {\small \(T^*_k\)};
\draw[ink,line width=1.5pt] plot[smooth] coordinates {(0.45,0.08) (0.6,0.2) (0.35,0.3) (0.55,0.425)};
\draw[ink,line width=1.5pt] plot[smooth] coordinates {(0,0.42) (0.3,0.435) (0.55,0.425) (1,0.415)};
\draw[ink,line width=1.5pt] plot[smooth] coordinates {(0,0.62) (0.45,0.63) (0.7,0.615) (1,0.625)};
\draw[ink,line width=1.5pt] plot[smooth] coordinates {(0.55,0.425) (0.72,0.48) (0.5,0.53) (0.7,0.615)};
\draw[ink,line width=1.5pt] plot[smooth] coordinates {(0.45,0.63) (0.6,0.72) (0.35,0.82) (0.5,0.93)};
\draw[ink,line width=1.5pt] plot[smooth] coordinates {(-1.6,0.32) (-0.7,0.335) (0,0.315) (0.5,0.33) (1,0.32)};
\draw[dualc,line width=1.5pt] plot[smooth] coordinates {(2.5,0.08) (2.35,0.2) (2.65,0.32) (2.45,0.43)};
\draw[dualc,line width=1.5pt] plot[smooth] coordinates {(2,0.425) (2.45,0.43) (3,0.415)};
\draw[dualc,line width=1.5pt] plot[smooth] coordinates {(2,0.615) (2.4,0.63) (3,0.62)};
\draw[dualc,line width=1.5pt] plot[smooth] coordinates {(2.45,0.43) (2.3,0.5) (2.55,0.56) (2.4,0.63)};
\draw[dualc,line width=1.5pt] plot[smooth] coordinates {(2.4,0.63) (2.6,0.74) (2.4,0.83) (2.55,0.93)};
\draw[dualc,line width=1.5pt] plot[smooth] coordinates {(2,0.33) (2.6,0.32) (3.5,0.335) (4.6,0.315)};
\draw[ink,line width=1.5pt] plot[smooth] coordinates {(0.53,0.522) (0.95,0.53) (1.35,0.52)};
\draw[dualc,line width=1.5pt] plot[smooth] coordinates {(1.52,0.527) (1.9,0.52) (2.37,0.527)};
\draw[black,line width=0.9pt] plot[smooth] coordinates {(1.6,0.08) (1.35,0.2) (1.65,0.36) (1.43,0.524) (1.6,0.68) (1.4,0.8) (1.55,0.93)};
\node[ink] at (0.2,0.53) {\small \(\kappa_k\)};\node[dualc] at (2.8,0.53) {\small \(\kappa^*_k\)};
\node at (1.14,0.565) {\small \(\chi_k\)};\node[ink] at (-1.1,0.375) {\small \(\zeta_j\)};
\node[ink] at (-0.2,0.435) {\small \(h^{\downarrow}_k\)};\node[ink] at (-0.2,0.625) {\small \(h^{\uparrow}_k\)};
\end{tikzpicture}
\caption{The event \(\mathcal E\) in the cell \(k=2j\), drawn with \(s\) as the vertical coordinate. Open paths are blue, dual-open paths red. Exactly one strand (black) passes between \(\partial V\) and \(\partial U\). It crosses \(\chi_k\) at the only place where the colour changes.}
\label{fig:cell}
\end{figure}

\paragraph{The event \(\mathcal E\).} It consists of the following conditions.
\begin{enumerate}
\item For each \(j\) an open path \(\zeta_j\) crosses \(Z_j\) from \(\mathrm{Mid}_{2j-1}\) to \(\mathrm{Mid}_{2j}\). For each \(k\) there are open paths \(h^\downarrow_k\) and \(h^\uparrow_k\) which cross \(T_k\cap b_1\) and \(T_k\cap b_3\) from one lateral side to the other. In the part of \(T_k\) between \(h_k^\downarrow\) and \(h_k^\uparrow\) an open path \(\kappa_k\) joins \(h_k^\downarrow\) to \(h_k^\uparrow\) and meets them only at its ends. An open path in the part of \(T_k\) below \(h_k^\downarrow\) joins the end \(s=-\frac14\) to \(h_k^\downarrow\), and an open path in the part of \(T_j\) beyond \(h^\uparrow_{2j-1}\) and \(h^\uparrow_{2j}\) joins these two.
\item The same holds with \(T^*\), \(Z^*\) and dual-open paths. Let \(\kappa_k^*\) be the path that corresponds to \(\kappa_k\).
\item For each \(k\) there is a curve \(\chi_k\) in \(\cT_j\cap b_2\) from \(\kappa_k\) to \(\kappa_k^*\), with interior between \(\kappa_k\) and \(\kappa_k^*\), which consists of an open path, one tile side and a dual-open path.
\end{enumerate}

\begin{lemma}\label{le:E}
\(\mathcal E\subset\mathcal G_n\).
\end{lemma}

\begin{proof}
By the first condition there is a simple open path \(\hat\kappa_j\) in \(T_j\) between the two ends of \(\cT_j\) which contains \(\kappa_{2j-1}\) and \(\kappa_{2j}\). Let \(\hat\kappa^*_j\) be a corresponding dual-open path in \(T_j^*\), and let \(\cU_j\) be the component of \(\cT_j\setminus(\hat\kappa_j\cup\hat\kappa_j^*)\) between them. It contains the interior of \(\mathrm{Mid}_j\). Strands do not cross open or dual-open paths. So a strand can leave \(\cU_j\) only through the two ends \(s=-\frac14\), which lie in \(U_n\), and it can cross \(\chi_k\) only through the tile side, at most once.

The curve \(\chi_k\) is a crosscut of \(\cU_j\) from \(\hat\kappa_j\) to \(\hat\kappa_j^*\). So it separates the end of \(\cU_j\) in cell \(k\) from the other end. Let \(\cU^-_k\) be the part which contains the end in cell \(k\), and \(\cU_j^0\) the part between \(\chi_{2j-1}\) and \(\chi_{2j}\). The set \(\mathrm{Mid}_k\cap\{s<0.5\}\) belongs to \(\cU_k^-\). The part of \(\mathrm{Mid}_j\) from \(\mathrm{Mid}_k\cap\{s>0.55\}\) to the other end of \(\cT_j\) does not meet \(\chi_k\), so it does not meet \(\cU^-_k\). In particular \(\mathrm{Mid}_k\cap b_3\) does not meet \(\cU_k^-\).

(1) \emph{No strand arc in \(\cU^-_k\) goes from \(\{s\le0.55\}\) in cell \(k\) to the complement of \(V_n\).} It would cross \(b_3\) in cell \(k\) from bottom to top without meeting \(\mathrm{Mid}_k\), hence inside \(T_k\) or inside \(T_k^*\). This is excluded by \(h^\uparrow_k\) and its dual counterpart.

(2) \emph{No strand arc in \(\cU^0_j\) enters \(U_n\).} The set \(\mathrm{Mid}_k\cap\{s<0.5\}\) is in \(\cU_k^-\), so the arc would cross \(b_1\) in one of the two cells from top to bottom inside \(T_k\) or \(T_k^*\). This is excluded by \(h_k^\downarrow\) and its dual counterpart.

(3) \emph{Every strand arc from \(U_n\) to the complement of \(V_n\) crosses some \(\chi_k\).} Consider the part after its last visit to \(\{s\le0.30\}\). It crosses the annulus \(b_0\). The paths \(\zeta_j\) and \(\zeta_j^*\) prevent it from crossing \(b_0\) inside one of the boxes \(Z_j\) or \(Z_j^*\), so it visits some \(\mathrm{Mid}_k\cap b_0\subset\cU_k^-\). From then on it stays in \(\cU_j\), because the ends of \(\cU_j\) have \(s<0.30\). By (1) it has to leave \(\cU_k^-\), so it crosses \(\chi_k\).

Exactly one strand passes through the tile side of \(\chi_k\). Follow it into \(\cU_k^-\). It cannot return through \(\chi_k\), so it reaches the end in cell \(k\) and enters \(U_n\). By (1) it does not leave \(V_n\) before. In the other direction it is in \(\cU_j^0\), where it does not enter \(U_n\) by (2), and it can leave \(\cU^0_j\) only through the other curve \(\chi\). After that it reaches \(U_n\) in the other cell, as before. The boxes \(\cT_j\cap b_2\) in the two cells lie in different components of \(\cT_j\cap V_n\), so between them the strand leaves \(V_n\). Hence this arc is a segment with ends in the cells \(2j-1\) and \(2j\), and the curves \(c_{2j-1}\) and \(c_{2j}\) lie in the parts of \(\cT_j\cap V_n\) in these cells. By (3) every segment with ends passes through one of these tile sides. So there are exactly \(N\) segments with ends, and \(\mathcal G_n\) holds.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:positive}]
We bound \(\phi(\mathcal E)\) from below in four steps. In each step the conditional probability, given what was revealed before, is at least a constant. The first condition concerns the tiles of the sets \(T_j\) and \(Z_j\), and the second those of \(T^*_j\) and \(Z_j^*\). These families are disjoint.

\emph{Step 1.} Consider the following increasing events: \(Z_j\) is crossed from \(\mathrm{Mid}_{2j-1}\) to \(\mathrm{Mid}_{2j}\); \(T_k\) is crossed lengthwise from \(s=-\frac14\) to the top of \(b_1\); \(T_k\cap b_1\) and \(T_k\cap b_3\) are crossed between their lateral sides; \(T_j\) is crossed lengthwise from the bottom of \(b_3\) in cell \(2j-1\) to the bottom of \(b_3\) in cell \(2j\). Nothing is revealed yet, and all of them occur together with probability at least \(c\), by positive association. If they occur, let \(h_k^\downarrow\) be the lowest crossing of \(T_k\cap b_1\) and \(h^\uparrow_k\) the highest crossing of \(T_k\cap b_3\). They can be found by revealing in \(T_k\) only the tiles below or on \(h_k^\downarrow\) and above or on \(h_k^\uparrow\), and the paths which lead to them are among these tiles. The part \(L_k\) of \(T_k\) between \(h_k^\downarrow\) and \(h_k^\uparrow\) remains unrevealed.

\emph{Step 2.} Do the same for the second family and dual-open paths, given all that was revealed in Step 1. The longer quads \(Q'\) in the crossing estimate can be taken in \(\mathrm{Mid}_j\), in the sets of the second family, and outside all \(\cT_j\) and \(Z_j\). Nothing is revealed there.

\emph{Step 3.} In \(L_k\) explore from the lateral side away from \(\mathrm{Mid}_k\) to find the first open path \(\kappa_k\) from \(h_k^\downarrow\) to \(h_k^\uparrow\). Compare with the free measure in the box \(T_k\cap\{0.36\le s\le0.69\}\). There, connections outside \(L_k\) identify only vertices of \(h_k^\downarrow\) with each other, and vertices of \(h_k^\uparrow\) with each other. In the real model \(h_k^\downarrow\) and \(h_k^\uparrow\) are open. So the real law in \(L_k\) dominates. An open path in the box which crosses \(T_k\cap\{0.40\le s\le0.65\}\) lengthwise contains a path in \(L_k\) from \(h_k^\downarrow\) to \(h_k^\uparrow\), and it exists with probability at least \(c\). The tiles between \(\kappa_k\) and \(\mathrm{Mid}_k\) remain unrevealed. Find \(\kappa_k^*\) in the same way.

\emph{Step 4.} Let \(\cT_j^+\) be a strip slightly wider than \(\cT_j\) on both sides, and let \(\mathcal Q\) be the part of \(\cT^+_j\cap b_2\) in cell \(k\). The paths \(\kappa_k\) and \(\kappa_k^*\) cross \(\mathcal Q\) between bottom and top. Reveal all tiles of \(\mathcal Q\) behind \(\kappa_k\) and behind \(\kappa_k^*\), that is, on the sides away from \(\mathrm{Mid}_k\). Then reveal the open cluster \(X\) of \(\kappa_k\) in \(\mathcal Q\), with the closed edges at its boundary. Let \(\mathcal O\) be the set of tiles of \(\mathcal Q\) which are still unrevealed. They lie between \(\kappa_k\) and \(\kappa_k^*\). No vertex of \(X\) belongs to a tile of \(\mathcal O\), and all revealed edges at any other vertex between \(\kappa_k\) and \(\kappa_k^*\) in the interior of \(\mathcal Q\) are closed. So, given all other tiles, the boundary partition for \(\mathcal O\) identifies only vertices on \(\partial\mathcal Q\). Hence the law on \(\mathcal O\) is dominated by the restriction to \(\mathcal O\) of the measure in \(\mathcal Q\) with wired boundary. Couple the two configurations so that \(\omega\le\omega'\) on \(\mathcal O\). By the crossing estimate for \(\mathcal Q\) and the shorter quad \(\cT_j\cap b_2\), with probability at least \(c\) there is a path \(\lambda\) in \(\mathcal Q\), dual-open in \(\omega'\), which starts beyond the outer lateral side of \(T_k\) and ends beyond that of \(T_k^*\). So it starts behind \(\kappa_k\) and ends behind \(\kappa_k^*\). Let \(\sigma_2\) be the first time at which \(\lambda\) visits \(\kappa_k^*\) or the part of \(T_k^*\) behind it, and \(\sigma_1\) the last time before \(\sigma_2\) at which \(\lambda\) crosses an open edge of \(X\cup\kappa_k\). It exists, since \(\lambda\) starts behind \(\kappa_k\). Between \(\sigma_1\) and \(\sigma_2\) the path is between \(\kappa_k\) and \(\kappa_k^*\). Its edges there belong to tiles of \(\mathcal O\), and are then dual-open in \(\omega\), or they are dual to closed edges at the boundary of \(X\). So in \(\omega\) a dual-open path leads to \(\kappa_k^*\) from a dual corner of a tile whose primal edge is open and belongs to \(X\cup\kappa_k\). Together with an open path in \(X\) to \(\kappa_k\) and one tile side this gives \(\chi_k\).

For smaller cells take the strips \(\cT_j\) inside them.
\end{proof}

\section{The limit of the exploration}\label{sec:limit}

Define segments, ends, the arcs \(c_k\), the good event \(\mathcal G\) and the pattern \(\alpha^*\) for the \(\CLE\) \(\Gamma\) in the same way, with \(U=U^t\) and \(V=U^{t'}\) in place of \(U_n\) and \(V_n\). Here a segment with ends is a maximal arc of a loop that meets \(U\), such that the arc avoids \(U\) and meets the complement of \(V\).

\begin{proposition}\label{pr:limit}
For almost every \((t,t')\in(0,\frac14)\times(\frac34,1)\) and almost every small common rotation of the intervals \(J_k\),
\[
\phi(\mathcal G_n,\ \alpha_n^*=\alpha)\longrightarrow\Prob(\mathcal G,\ \alpha^*=\alpha)\qquad\text{for all }\alpha\in\LP_N,
\]
and \(\Prob(\mathcal G)>0\).
\end{proposition}

\begin{proof}
By \ref{I:oai} we can assume that \(\Gamma_n\to\Gamma\) almost surely. Replace \(s\) by its truncation to \([-2,2]\), which is continuous on \(\sph\) and defines the same sets.

\emph{Generic parameters.} For a loop \(\gamma\) of \(\Gamma\), parametrized by the circle, and intervals \(I\) with rational end points, the numbers \(\min_Is\circ\gamma\) and \(\max_Is\circ\gamma\) form a countable set. By Fubini's theorem, for almost every \(t\) the number \(t\) is almost surely not among them. Then each maximal arc of \(\gamma\) in \(\{s\ge t\}\) satisfies \(s>t\) in its interior, and \(s\) takes values below \(t\) arbitrarily close to each of its ends, outside the arc. Given such a \(t\), for almost every \(t'\) the number \(t'\) is almost surely not among these numbers and not among the maxima of \(s\circ\gamma\) over the maximal arcs. Finally, the extreme values of \(\theta\) on the arcs \(c(z)\) are countably many. So for almost every rotation none of them is an end point of a \(J_k\).

\emph{Stability.} A segment with ends goes from \(\{s\ge t'\}\) to \(\{s=t\}\), so its diameter is at least some \(d>0\). Only finitely many loops of \(\Gamma\) have diameter at least \(d/2\), and for large \(n\) they are matched, with uniformly close parametrizations, to the loops of \(\Gamma_n\) which carry segments with ends. By uniform continuity the number of segments on a loop is bounded, and their parameter lengths are bounded below. Let \([a,b]\) be the parameter interval of a segment of \(\gamma\). Since \(s>t\) in the interior and \(s<t\) at points close to \(a\) and \(b\) outside \([a,b]\), the matched loop has for large \(n\) exactly one maximal arc avoiding the interior of \(U_n\) with parameter interval close to \([a,b]\), and its ends converge to \(a\) and \(b\). Since \(\max_{[a,b]}s\circ\gamma>t'\), this arc leaves \(V_n\). Conversely, a limit of parameter intervals of segments of the loops in \(\Gamma_n\) is an interval on which \(s\ge t\) and \(\max s\ge t'\), and it is contained in the interval of a segment of \(\gamma\). At its ends \(s=t\), so it is the whole interval. The parameter lengths are bounded below, so two disjoint segments cannot converge to the same one. So for large \(n\) the segments with ends of \(\Gamma_n\) correspond to those of \(\Gamma\), and they follow each other along the loops in the same order. For the same reason the last visit to \(\{s\ge t'\}\) before an end is stable, and the arcs \(c(z)\) converge uniformly. Since no extreme value of \(\theta\) is an end point of a \(J_k\), for large \(n\) the condition \(c(z)\subset N_k\) holds for \(\Gamma_n\) if and only if it holds for \(\Gamma\). The two pairings of the ends are read along the loops, so they agree. Hence the indicator function of \(\{\mathcal G_n,\alpha^*_n=\alpha\}\) converges almost surely.

Taking the sum over \(\alpha\) and using Proposition~\ref{pr:positive}, \(\Prob(\mathcal G)=\lim\phi(\mathcal G_n)>0\).
\end{proof}

The argument does not require that different strands stay away from each other or from \(\partial D\). The pairings are read from the parametrized loops, and a near encounter of two strands does not change them.

We always take parameters as in Proposition~\ref{pr:limit}. With Proposition~\ref{pr:compare} it gives
\begin{equation}\label{eq:sandwich}
\limsup_n\Prob_n(\Pi_n\ge\pi)\le\Prob(\pi_{\alpha^*}\ge\pi\mid\mathcal G)\quad\text{and}\quad\liminf_n\Prob_n(\Pi_n\ge\pi)\ge\Prob(\pi_{\alpha^*}\ge\pi\mid\mathcal G)
\end{equation}
for the easier and the harder shape, respectively.

\section{The continuum law and the end of the proof}\label{sec:end}

Let \(\Omega\) be a simply connected domain with \(2N\) marked prime ends \(x\) and an exterior link pattern \(\beta\). The \emph{multichordal} \(\CLE_\kappa\) of Ambrosio, Miller and Yuan \cite{AMY} consists of \(N\) random curves which connect the marked points in a random planar pattern, and a nested \(\CLE_\kappa\) in each complementary component. Its definition is recalled in the appendix.

\begin{proposition}\label{pr:pattern}
The curves of the multichordal \(\CLE_\kappa\) in \((\Omega;x;\beta)\), \(4<\kappa\le6\), connect the marked points in the pattern \(\alpha\) with probability \(\sqrt q^{\,\ell(\alpha,\beta)}\cZ_\alpha(\mathring x)/\cF_\beta(\mathring x)\).
\end{proposition}

This is stated as a conjecture after Theorem~1.6 of \cite{AMY}. The proof is in the appendix. By Lemma~\ref{le:loops}, for \(\beta=\sep\) the probability that \(\pi_\alpha\ge\pi\) is the function \(p_\pi(\Omega;x)\) in \eqref{eq:p}.

\begin{lemma}\label{le:continuum}
On \(\mathcal G\) let \(\Gamma_{\mathrm{out}}\) be the collection of all maximal arcs of loops of \(\Gamma\) which avoid \(U\) and meet the complement of \(V\), including whole loops, and let \(V^*\) be the component of the complement of \(\Gamma_{\mathrm{out}}\) which contains \(U\). Then \(V^*\) is simply connected, \(U\subset V^*\subset V\), the ends \(z_1,\dots,z_{2N}\) are marked points of \(V^*\) in this order, and
\[
\Prob(\mathcal G,\ \pi_{\alpha^*}\ge\pi)=\E\bigl[\1_{\mathcal G}\,p_\pi(V^*;z_1,\dots,z_{2N})\bigr].
\]
\end{lemma}

\begin{proof}
Let \(o\in D\), and let \(\varepsilon\) be so small that \(o\in U\). Let \(D^*\) be the domain in \ref{I:gmq}. If \(\cl V\subset D^*\), the loops outside \(D^*\) do not meet \(V\), so that \(\mathcal G\), \(\alpha^*\) and \(V^*\) are the same for \(\Gamma\) and for the loops in \(D^*\). Given \(D^*\), the latter form a nested \(\CLE_\kappa\) in the simply connected domain \(D^*\). As \(\cl U\) is a compact subset of \(V\), Theorem~1.12 of \cite{AMY} applies to the pair \((U,V)\). It says that, given \(\Gamma_{\mathrm{out}}\), the remaining parts of the loops form a multichordal \(\CLE_\kappa\) in \(V^*\), whose marked points are the ends, with the exterior pattern induced by \(\Gamma_{\mathrm{out}}\). The event \(\mathcal G\) is determined by \(\Gamma_{\mathrm{out}}\), and on it this pattern is \(\sep\). By Proposition~\ref{pr:pattern} the conditional probability of \(\{\pi_{\alpha^*}\ge\pi\}\) is \(p_\pi(V^*;z)\). Let \(t_0\to-\infty\).

If \(V^*\) were not contained in \(V\), it would contain a ball in the interior of the complement of \(V\). The loops of a nested \(\CLE\) are dense, so the ball would contain a loop, and this loop belongs to \(\Gamma_{\mathrm{out}}\).
\end{proof}

\begin{lemma}\label{le:harmonic}
There are numbers \(\eta(\varepsilon)\to0\) such that on \(\mathcal G\), for both shapes and all \(k\), the harmonic measures seen from \(o\) of the boundary arc \((z_k,z_{k+1})\) of \(V^*\) and of the arc \((x_k,x_{k+1})\) of \(D\) differ by at most \(\eta(\varepsilon)\).
\end{lemma}

\begin{proof}
Let \(b\) be a Brownian motion from \(o\) with exit times \(\tau_U\le\tau_{V^*}\le\tau_V\) and \(\tau_D\). As \(\varepsilon\to0\), \(\tau_U\) and \(\tau_V\) converge almost surely to \(\tau_D\). From below this holds because every compact subset of \(D\) is contained in \(U\) for small \(\varepsilon\). From above it holds because every point of \(\partial D\) is regular for the exterior of \(\cl D\), which is connected and has the point in its closure. So the diameter of \(b\) between the first and the last of these times tends to zero, and \(b(\tau_D)\) is almost surely not a marked point. The cells shrink to the marked points. So with probability at least \(1-\eta(\varepsilon)\) there is \(k\) with \(b(\tau_D)\in(x_k,x_{k+1})\), and between \(\tau_U\) and \(\tau_V\) the path \(b\) stays in a small neighbourhood of this point which lies between the cells \(k\) and \(k+1\) and does not meet them. The components of \(V^*\setminus\cl U\) next to the arc of \(\partial U\) from \(z_k\) to \(z_{k+1}\) lie between the crosscuts \(c_k\) and \(c_{k+1}\) of \(V\setminus\cl U\), and their part of \(\partial V^*\) belongs to the arc \((z_k,z_{k+1})\). Between \(\tau_U\) and \(\tau_{V^*}\) the path is in \(\cl U\) or in such a component. So it leaves \(V^*\) through the arc \((z_k,z_{k+1})\). The exceptional probability depends only on \(U\), \(V\) and the cells.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
By conformal invariance \(p_\pi\) is a function of the harmonic measures of the \(2N\) boundary arcs seen from \(o\), and it is continuous at \((D;x)\). By Lemma~\ref{le:harmonic}, \(|p_\pi(V^*;z)-p_\pi(D;x)|\le\eta'(\varepsilon)\) on \(\mathcal G\) with \(\eta'(\varepsilon)\to0\). By Lemma~\ref{le:continuum}, \(\Prob(\pi_{\alpha^*}\ge\pi\mid\mathcal G)\) differs from \(p_\pi(D;x)\) by at most \(\eta'(\varepsilon)\), for both shapes. With \eqref{eq:sandwich}
\[
p_\pi(D;x)-\eta'(\varepsilon)\le\liminf_n\Prob_n(\Pi_n\ge\pi)\le\limsup_n\Prob_n(\Pi_n\ge\pi)\le p_\pi(D;x)+\eta'(\varepsilon).
\]
Let \(\varepsilon\to0\). This is \eqref{eq:goal}, and the theorem follows as explained in Section~\ref{sec:reduce}.
\end{proof}

\section{A simulation for three arcs}\label{sec:sim}

We simulated the case \(N=3\), \(q=3\) with separately wired arcs in a box of \(L\times L\) vertices, with the Swendsen--Wang algorithm \cite{SW}. Up to rounding to the lattice, the polygon is conformally equivalent to a regular hexagon with its corners marked. There the limits are \(0.4912\) for no connection, \(0.1150\) for each pattern with exactly two connected arcs, and \(0.1637\) if all three arcs are connected. The \(\cF_\beta\) were computed by quadrature from the Coulomb gas integrals, and the \(\cZ_\alpha\) from the linear system in \eqref{eq:fpw}. For \(L=4\) the program agrees with the exact enumeration of all \(2^{24}\) configurations. Table~\ref{tab:sim} gives the frequencies, and the ratio \(r=\bar P/\sqrt{P_0P_3}\), where \(P_0\), \(P_3\) are the probabilities of no connection and of all connections and \(\bar P\) is the mean of the other three.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
& none & \(\{1,2\}\) & \(\{2,3\}\) & \(\{1,3\}\) & all & \(r\)\\
\midrule
\(L=16\) & 0.4436(13) & 0.1290(6) & 0.1053(6) & 0.1306(6) & 0.1915(10) & 0.4172(17)\\
\quad distance & \(-0.0470\) & \(+0.0206\) & \(-0.0009\) & \(-0.0006\) & \(+0.0280\) & \(+0.0103\)\\
\(L=32\) & 0.4602(19) & 0.1268(7) & 0.1187(10) & 0.1127(9) & 0.1816(15) & 0.4129(26)\\
\quad distance & \(-0.0309\) & \(+0.0128\) & \(-0.0021\) & \(+0.0023\) & \(+0.0179\) & \(+0.0072\)\\
\(L=64\) & 0.4702(9) & 0.1233(6) & 0.1114(6) & 0.1188(4) & 0.1763(8) & 0.4092(12)\\
\quad distance & \(-0.0210\) & \(+0.0067\) & \(+0.0006\) & \(+0.0011\) & \(+0.0126\) & \(+0.0036\)\\
\(L=128\) & 0.4806(40) & 0.1165(11) & 0.1134(14) & 0.1189(14) & 0.1707(32) & 0.4058(31)\\
\quad distance & \(-0.0106\) & \(+0.0018\) & \(+0.0001\) & \(+0.0018\) & \(+0.0070\) & \(+0.0002\)\\
\bottomrule
\end{tabular}
\caption{Frequencies of the connected sets of arcs for \(q=3\), with standard errors of the last digits, and their distance from the formula at the marked points used. With the boundary vertices numbered counterclockwise from a corner, starting at \(0\), the wired arcs are \(8\)--\(19\), \(27\)--\(37\), \(50\)--\(56\) for \(L=16\); \(17\)--\(40\), \(55\)--\(78\), \(103\)--\(116\) for \(L=32\); \(33\)--\(82\), \(111\)--\(158\), \(209\)--\(236\) for \(L=64\); \(66\)--\(165\), \(223\)--\(319\), \(420\)--\(476\) for \(L=128\). The marked points are halfway to the next vertex. There were one run of \(1.2\cdot10^6\) sweeps, one of \(7\cdot10^5\), nine of \(2.2\cdot10^5\) and seven of \(5.5\cdot10^4\), after about \(5\%\) more for equilibration. The errors come from \(40\) blocks for \(L\le32\) and from the scatter of the runs for \(L\ge64\).}
\label{tab:sim}
\end{table}

The approach to the limit is slow. For no connection and for all connections the distance is many standard errors for \(L\le64\) and still more than two for \(L=128\), and up to \(L=64\) it decreases more slowly than \(1/L\). It also depends on where the marked points are put between two vertices. A quarter of a lattice unit closer to the wired arcs, the first distance for \(L=64\) would be \(-0.0304\). The ratio \(r\) does not change under duality. We chose it after we had seen the other distances. For \(L=16\), \(32\) and \(64\) it is about six, three and three standard errors above the formula, and for \(L=128\) it agrees. So the data approach the formula, but they do not test the theorem sharply. They are not used in the proof.

\appendix
\section{The pattern of a multichordal CLE}

We prove Proposition~\ref{pr:pattern}. Let \(4<\kappa\le6\) and \(\nu=\sqrt q=-2\cos(4\pi/\kappa)\). By conformal invariance we can take a disk with \(2N\) marked points. For a domain \(\Omega\) with smooth boundary near the marked points let \(\cZ_\alpha(\Omega;x)=\prod_i|\varphi'(x_i)|^h\cZ_\alpha(\mathring x)\), and let \(H_\Omega(x,y)\) be the boundary Poisson kernel, normalized such that \(H_{\Hh}(x,y)=|x-y|^{-2}\). In the components of \(\Omega\) cut by curves the remaining marked points are almost surely on smooth parts of the boundary.

\paragraph{Cascade relation.} For a link \(e=\{a,b\}\in\alpha\) let \(\eta\) be a chordal \(\SLE_\kappa\) in \(\Omega\) from \(x_a\) to \(x_b\), and let \(E_\alpha(\eta)\) be the event that for every other link of \(\alpha\) both ends lie on the boundary of one component of \(\Omega\setminus\eta\). Then
\begin{equation}\label{eq:cascade}
\cZ_\alpha(\Omega;x)=H_\Omega(x_a,x_b)^h\,\E\Bigl[\1_{E_\alpha(\eta)}\prod_C\cZ_{\alpha_C}(C)\Bigr],
\end{equation}
where \(C\) runs over the components of \(\Omega\setminus\eta\) with marked points on the boundary, and \(\alpha_C\) consists of the links in \(C\). Feng, Liu, Peltola and Wu prove this for \(4<\kappa<8\) \cite[Lemma~4.7]{FLPW}, and \cite[(4.11)]{FPW} states it for one link. In the arXiv version of \cite{Wu}, (6.2) has a smaller event, which depends on the link, and the argument given there does not cover \(\kappa=6\). (We have not compared the published version.) We include a short proof for \(\kappa\le6\).

\begin{lemma}\label{le:cascade}
Let \(4<\kappa\le6\). Then \eqref{eq:cascade} holds for every \(\alpha\) and every link \(e\) of \(\alpha\).
\end{lemma}

\begin{proof}
We use induction on \(N\). For \(N=1\) there is nothing to show. Let \(N\ge2\), suppose that \eqref{eq:cascade} holds for fewer links, and let \(\cZ_\alpha^e\) be its right side.

(i) \emph{\(\cZ^e_\alpha\) does not depend on \(e\).} Let \(N=2\) and let \(f\) be the other link. By \cite[Propositions~3.6 and 6.10]{Wu} there is a unique law of a pair of curves with pattern \(\alpha\) and with \(\SLE_\kappa\) as conditional laws, and the marginal law of \(\eta_e\) is \(\SLE_\kappa\) weighted by a constant times \(H_C(f)^h\) on \(E_\alpha(\eta_e)\). So the measures
\begin{equation}\label{eq:pair}
H_\Omega(e)^h\,\SLE_\Omega(d\eta_e)\,\1_{E_\alpha(\eta_e)}\,H_C(f)^h\,\SLE_C(d\eta_f)
\end{equation}
for \((e,f)\) and for \((f,e)\) are both multiples of this law. The mass of \eqref{eq:pair} is \(H_\Omega(e)^hH_\Omega(f)^hG\), where \(G\) is a function of the cross-ratio. Relabelling the four points by \(i\mapsto i+2\) exchanges \(e\) and \(f\) and preserves the cross-ratio, and \(\SLE_\kappa\) is reversible. So both masses are equal, and \eqref{eq:pair} is symmetric. For \(N\ge3\) and two links \(e,f\) insert \eqref{eq:cascade} for \(f\) in the component which contains \(f\). Then \(\cZ_\alpha^e\) is the integral over the measure \eqref{eq:pair} for the pattern \(\{e,f\}\) of the indicator function that no other link is split by the two curves, times the product of the partition functions of the components of \(\Omega\setminus(\eta_e\cup\eta_f)\). This is symmetric in \(e\) and \(f\).

(ii) \emph{Differential equations.} Let \(e=\{a,b\}\) and explore \(\eta\) from \(x_a\). By the domain Markov property and conformal covariance, the conditional expectation of the variable in \eqref{eq:cascade} is \(\prod_{i\ne a,b}g_t'(x_i)^h\) times \(\cZ_\alpha^e/H_\Omega(x_a,x_b)^h\) at the images of the marked points. This is a local martingale, so \(\cZ_\alpha^e\) is a weak solution of the equation for \(x_a\), and by reversibility of that for \(x_b\). By (i) it solves all \(2N\) equations. This system is hypoelliptic \cite[Section~4]{FLPW}, so \(\cZ_\alpha^e\) is smooth. The covariance under M\"obius maps is clear.

(iii) \emph{Bounds.} Since \(h\ge0\) and \(H_C\le H_\Omega\), we have \(0<\cZ_\alpha^e\le\prod_{\{a,b\}\in\alpha}H_\Omega(x_a,x_b)^h\).

(iv) \emph{Asymptotics as \(x_j,x_{j+1}\to\xi\).} If \(\{j,j+1\}\in\alpha\), take this link for \(e\). The curve \(\eta\) shrinks to \(\xi\) in probability, so \(\cZ_\alpha^e/H_\Omega(x_j,x_{j+1})^h\to\cZ_{\alpha\setminus e}\) by (iii) and bounded convergence. Suppose that \(\{j,j+1\}\notin\alpha\). If \(\kappa<6\), then \(h>0\) and by (iii) \(\cZ_\alpha^e/H_\Omega(x_j,x_{j+1})^h\to0\). If \(\kappa=6\), then \(h=0\) and we need \(\cZ^e_\alpha\to0\). Let \(a\) and \(b\) be the partners of \(j\) and \(j+1\), and take \(e=\{j,a\}\). By (iii) \(\cZ_\alpha^e\) is at most the probability that \(\eta\) does not separate \(x_{j+1}\) from \(x_b\). Map \(\Omega\) to \(\Hh\) and \(x_a\) to \(\infty\). By scaling, the probability that \(\SLE_6\) from \(x_j\) hits the interval between \(x_{j+1}\) and \(x_b\) tends to one as \(x_{j+1}-x_j\to0\). If it does, it separates \(x_{j+1}\) from \(x_b\). So \(\cZ^e_\alpha\to0\).

By (ii) to (iv) and the uniqueness theorem \cite[Lemma~1]{FK}, see \cite[Theorem~2.6]{FPW}, \(\cZ^e_\alpha=\cZ_\alpha\).
\end{proof}

\paragraph{Fixed patterns.} By \cite[Theorem~1.3]{AMY} there is a unique law \(P_\alpha\) on families of curves with pattern \(\alpha\) which is invariant under resampling each single curve as a chordal \(\SLE_\kappa\) in its domain.

\begin{lemma}\label{le:peel}
For every link \(e\) of \(\alpha\),
\begin{equation}\label{eq:peel}
\cZ_\alpha(\Omega;x)\,P_\alpha(d\eta_1\cdots d\eta_N)=H_\Omega(x_a,x_b)^h\,\SLE_\Omega(d\eta_e)\,\1_{E_\alpha(\eta_e)}\prod_C\cZ_{\alpha_C}(C)\,P_{\alpha_C}(\,\cdot\,).
\end{equation}
\end{lemma}

\begin{proof}
We use induction on \(N\). The case \(N=1\) is clear. Let \(\mu_e\) be the right side. Its mass is \(\cZ_\alpha(\Omega;x)\) by \eqref{eq:cascade}. For \(N=2\) it is the measure \eqref{eq:pair}, which is a multiple of the unique pair law, that is, of \(P_\alpha\). So \(\mu_e=\cZ_\alpha P_\alpha\) for both links.

Let \(N\ge3\) and let \(e\ne f\) be two links. By the induction hypothesis in the component \(C\) which contains \(f\),
\[
\mu_e=\mu_{e,f}(d\eta_e\,d\eta_f)\cdot\1\{\text{no other link is split by }\eta_e\text{ and }\eta_f\}\cdot\prod\cZ P,
\]
where \(\mu_{e,f}\) is the measure \eqref{eq:pair} for the two links \(e,f\) alone, and the last product is over the components of \(\Omega\setminus(\eta_e\cup\eta_f)\) with marked points. As shown in the proof of Lemma~\ref{le:cascade}, \(\mu_{e,f}\) is symmetric in \(e\) and \(f\). The other factors are symmetric as well. Hence \(\mu_e=\mu_f\). Given \(\eta_e\), the measure \(\mu_e\) is invariant under resampling any other curve. Since \(\mu_e=\mu_f\), it is also invariant under resampling \(\eta_e\). By uniqueness \(\mu_e=\cZ_\alpha P_\alpha\).
\end{proof}

\paragraph{Random patterns.} We recall the definition in \cite[Definitions~1.4 and 1.5]{AMY}. The law for \(N=2\) is due to Miller and Werner \cite{MW}. For \(N=1\) the curve is a chordal \(\SLE_\kappa\). For \(N=2\) and the exterior pattern \(\{\{1,4\},\{2,3\}\}\) the interior pattern is \(\{\{1,2\},\{3,4\}\}\) with probability \(Y(r)/(Y(r)+\nu Y(1-r))\), where
\[
Y(r)=r^{2/\kappa}(1-r)^{1-6/\kappa}{}_2F_1\Bigl(\frac4\kappa,1-\frac4\kappa;\frac8\kappa;r\Bigr),\qquad r=\frac{(x_3-x_2)(x_4-x_1)}{(x_3-x_1)(x_4-x_2)},
\]
and given the interior pattern \(\alpha\) the curves have the law \(P_\alpha\). For the other exterior pattern the points are rotated. Let \(N\ge2\). For four marked points \(J\) let \(\mathcal E_J\) be the event that two of the curves have their ends in \(J\) and lie on the boundary of the same component \(\Omega_J\) of the complement of the other curves. The kernel \(K_J\) does nothing outside \(\mathcal E_J\). On \(\mathcal E_J\) it resamples these two curves by the law for two curves in \(\Omega_J\), with the exterior pattern \(\beta_J\) induced by \(\beta\) and the other curves. The law of the multichordal \(\CLE_\kappa\) is the unique law which is invariant under all \(K_J\) \cite[Theorem~1.6(i)]{AMY}.

\begin{proof}[Proof of Proposition~\ref{pr:pattern}]
Let \(Q=\sum_{\alpha\in\LP_N}\nu^{\ell(\alpha,\beta)}\cZ_\alpha P_\alpha\). We show that \(Q\) is invariant under every \(K_J\). Fix the pattern \(d\) of the other \(N-2\) curves. On \(\mathcal E_J\) both planar pairings \(\tau\) of \(J\) are possible. Peel off the curves of \(d\) one by one, in a fixed order, with Lemma~\ref{le:peel}. On \(\mathcal E_J\) the points of \(J\) stay on the boundary of one component at every stage, for both \(\tau\). So all factors are the same for both \(\tau\), except the last one, and on \(\mathcal E_J\)
\[
Q(d\text{-curves},\tau,J\text{-curves})=\mu_d(d\text{-curves})\;\nu^{\ell(d\cup\tau,\beta)}\,\cZ_\tau(\Omega_J)\,P_\tau(J\text{-curves})
\]
with a measure \(\mu_d\) which does not depend on \(\tau\). Joining \(\beta\) with the \(d\)-curves gives \(\beta_J\) and a number \(m\) of closed loops, so \(\ell(d\cup\tau,\beta)=m+\ell(\tau,\beta_J)\). Here \(\ell(\tau,\beta_J)\) is \(2\) for \(\tau=\beta_J\) and \(1\) otherwise. So given the \(d\)-curves the pairing is \(\beta_J\) or the other one with odds \(\nu\cZ_{\beta_J}(\Omega_J):\cZ_{\mathrm{other}}(\Omega_J)\), and given \(\tau\) the two curves have the law \(P_\tau\). Since
\[
\cZ_{\{\{1,2\},\{3,4\}\}}/\cZ_{\{\{1,4\},\{2,3\}\}}=Y(r)/Y(1-r)
\]
this is the law for two curves above. The last identity follows from the explicit formula for \(N=2\) \cite[Proposition~C.4]{FLPW}: with \(f(r)={}_2F_1(\frac4\kappa,1-\frac4\kappa;\frac8\kappa;r)\) the left side is \((\frac{1-r}r)^{-2h}\,r^{2/\kappa}f(r)/((1-r)^{2/\kappa}f(1-r))\), and \(-2h=1-\frac6\kappa\). So \(Q\) is invariant under \(K_J\). By uniqueness \(Q\), normalized, is the law of the curves of the multichordal \(\CLE_\kappa\), and the pattern \(\alpha\) has probability proportional to \(\nu^{\ell(\alpha,\beta)}\cZ_\alpha\).
\end{proof}

\section*{AI assistance}
AI tools were used to develop the proof, search the literature, run the simulation and the numerical checks, carry out separate informal checks of the argument and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}